\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,bookmarksdepth=2,pdflang={en}]{hyperref}
\newcommand{\Zp}{\mathbb Z_p}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{proposition}[lemma]{Proposition}
\numberwithin{equation}{section}

\allowdisplaybreaks[1]
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\negint}{\mathbb Z_{\le 0}}
\newcommand{\Fcal}{\mathcal F}
\newcommand{\hyp}{{}_2F_1}
\newcommand{\unit}{\Zp^\times}
\newcommand{\Bp}{\mathcal B_p}
\newcommand{\Mu}{\mu_{a,b}}
\newcommand{\vv}{v_p}
\newcommand{\wt}{\widetilde\psi_p}

\newcommand{\dd}{\mathrm d}
\newcommand{\bbone}{\mathbf 1}
\title[Balanced logarithmic Gauss functions]{Balanced logarithmic $p$-adic Gauss functions at $t=1$}
\date{December 29, 2026}
\hypersetup{pdftitle={Balanced logarithmic p-adic Gauss functions at t=1},pdfauthor={Santiago Pineda Montoya and Vedran Mendusic}}
\begin{document}
\begin{abstract}
For an odd prime $p$ we study the value at one of the logarithmic Gauss
function with parameters $i/N,j/N$ and $(i+j)/N$, where $N$ divides
$p-1$ and $i+j\le N$. We give a proof of the vanishing predicted by
Nemoto for the lift $t\mapsto t^p$. As the lift varies over
$t\mapsto(1+pz)t^p$, the special value defines a bijective isometry of
the $p$-adic integers. Reflection of the truncated differential equation
identifies the limiting distribution through its binomial moments.
Terminating Jacobi polynomials then evaluate the integral in terms of
the parameter residues. A carry in the first digit gives a Morita gamma quotient
for this integral. We also obtain a limit theorem for nonperiodic
parameters whose digits add without carries.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Asakura's logarithmic hypergeometric functions occur in syntomic
regulators \cite{Asakura}. Nemoto \cite{Nemoto} introduced general
lower parameters and computed values at one for a Gauss family.
For lower parameter equal to the sum of the two upper parameters,
his computations suggested an exact zero. His proof in
\cite[Theorem~1.3]{Nemoto} treats lower parameter one. The difficulty
with a variable lower parameter is that a natural approximation by
terminating series can violate the hypotheses of the truncation theorem.
We construct an integral which is continuous even at the excluded
parameters. This allows us to do the computation on polynomials.

\subsection{Notation and main results}
Fix an odd prime $p$ and normalize $\vv(p)=1$. For $x\in\Zp$ write
$[x]$ for the integer in $[0,p-1]$ representing $-x$ modulo $p$ and
$x'=(x+[x])/p$ for its Dwork prime. Write $(x)_k=\prod_{j=0}^{k-1}(x+j)$,
with $(x)_0=1$. For $a,b\in\Zp$ and $c=a+b\notin\negint$, put
\[
 C_k=\frac{(a)_k(b)_k}{(c)_k k!},\quad
 C'_k=\frac{(a')_k(b')_k}{(c')_k k!},\quad
 F_q(t)=\sum_{0\le k<q} C_k t^k,\quad S_e=F_{p^e}(1).
\]
Here $c'\notin\negint$, since $c=pc'-[c]$. We use the shifted digamma function
$\wt=\psi_p+\gamma_p$ of \cite[\S3]{Nemoto}, the continuous extension of
$\wt(m)=\sum_{1\le h<m,\ p\nmid h}1/h$ for positive integers $m$.
Put $d_0=\wt(a)+\wt(b)-\wt(c)$. For $\lambda\in 1+p\Zp$ and
$\sigma_\lambda(t)=\lambda t^p$, write
\begin{equation}\label{eq:D}
 D_0(\lambda)=d_0-\frac{\log\lambda}{p},\qquad
 D_k(\lambda)=
 \begin{cases}
 C_k/k,& p\nmid k,\\
 (C_k-\lambda^{k/p}C'_{k/p})/k,& p\mid k
 \end{cases}
 \qquad(k\ge1).
\end{equation}
The logarithm is given by its power series at one.
These are the coefficients of the logarithmic numerator in
\cite[Definition~3.3 and (4.1)]{Nemoto}. Whenever the denominators
are units and the limit exists, set
\[
 L_e(\lambda)=\frac{\sum_{0\le k<p^e}D_k(\lambda)}{S_e},
 \qquad L(\lambda)=\lim_{e\to\infty}L_e(\lambda).
\]
In the range of Nemoto's special-value construction this is
$\Fcal^{(\sigma_\lambda)}_{a,b;c}(1)$, as we detail in
\S\ref{sec:identify}. For general parameters $L$ denotes only the stated
limit. Write $\Gamma_p$ for Morita's gamma function \cite{Morita}, with
$\Gamma_p(m)=(-1)^m\prod_{1\le j<m,\,p\nmid j}j$ for $m\ge1$, and put
$\Bp(a,b)=\Gamma_p(a)\Gamma_p(b)/\Gamma_p(a+b)$.

\begin{introtheorem}[Special value at one]\label{thm:A}
Let $N\mid p-1$ be positive and $1\le i,j<N$, $i+j\le N$.
For $a=i/N$, $b=j/N$ and $c=a+b$, one has
\[
 \Fcal^{(\sigma_1)}_{a,b;c}(1)=0,\qquad
 d_0+\sum_{1\le k<p^e}\frac{C_k}{k}
       -\frac1p\sum_{1\le k<p^{e-1}}\frac{C_k}{k}
   \in p^e\Zp\qquad(e\ge1).
\]
\end{introtheorem}
The first assertion is \cite[Conjecture~1.2]{Nemoto}.
The new range in this comparison is $i+j<N$. The prime two has no
admissible pair. The proof is in \S\ref{sec:identify}.

\begin{introtheorem}[Variation of the lift]\label{thm:B}
Let $a,b\in\Zp$, $c=a+b\notin\negint$. Suppose that the digits $A_i,B_i$
of $-a,-b$, starting at place zero, satisfy $A_i+B_i\le p-1$ at every
place. Then all $S_e$ are units and for every $\lambda\in 1+p\Zp$,
\begin{equation}\label{eq:B}
 L(\lambda)=-\frac{\Bp(a,b)}p
 \int_1^\lambda \hyp(a',b';1;1-u)\,\frac{\dd u}{u}.
\end{equation}
The integral is the power series primitive vanishing at one.
The map $z\mapsto L(1+pz)$ is a bijective isometry $\Zp\to\Zp$.
In particular,
\[
 L(1)=0,\qquad \vv(L(\lambda))=\vv(\lambda-1)-1\quad(\lambda\ne1).
\]
\end{introtheorem}
Here $\hyp(\alpha,\beta;1;t)=\sum_{j\ge0}
(\alpha)_j(\beta)_j t^j/(j!)^2$. The proof in \S\ref{sec:lifts}
also gives the formula for the special values of Theorem~\ref{thm:A}
at every admissible multiplier.
\begin{introcorollary}[Finite precision]\label{thm:C}
Under the hypotheses of Theorem~\ref{thm:B}, suppose further that
$A_i,B_i\ge1$ at every place. For every $e\ge1$ and every
$\lambda\in1+p\Zp$ one has $L_e(\lambda)\equiv L(\lambda)\pmod{p^e}$.
In particular,
\[
 d_0+\sum_{1\le k<p^e}\frac{C_k}{k}
       -\frac1p\sum_{1\le k<p^{e-1}}\frac{C'_k}{k}\in p^e\Zp.
\]
\end{introcorollary}
The proof in \S\ref{sec:periodic} uses periodic approximations, so that
the precision is retained after taking a limit of parameters.

\section{Proof strategy and dependencies}
At $t=1$ reflection makes the lower parameter of the differential
equation equal to one. This gives binomial moments with no small
denominators in the parameters. Mahler's interpolation theorem
\cite{Mahler} lets us take limits against the continuous function
representing the logarithmic coefficients. We evaluate the resulting
integral first at terminating parameters and then by density. A second
application of density describes the part of the measure supported on
$p\Zp$, which is exactly the part affected by $\lambda$.

\begin{center}
\begin{tikzpicture}[x=4.63cm,y=1.25cm, every node/.style={align=center,font=\small},
 innerstep/.style={draw,rounded corners=1.5pt,text width=3.95cm,minimum height=8.5mm},
 ext/.style={innerstep,dashed,draw=citeblue}, result/.style={innerstep,thick,fill=black!6},
 arr/.style={-{Stealth[length=1.6mm]},thin}]
\node[ext] (M) at (0,0) {Mahler \cite{Mahler}};
\node[innerstep] (C) at (1,0) {Unit products\\Lemma \ref{lem:f}};
\node[innerstep] (D) at (2,0) {Digit test\\Lemma \ref{lem:digits}};
\node[innerstep] (P) at (0,-1.2) {Jacobi polynomials\\Lemma \ref{lem:jacobi}};
\node[innerstep] (R) at (1,-1.2) {Reflected moments\\Lemma \ref{lem:reflect}};
\node[ext] (N) at (2,-1.2) {Nemoto \cite{Nemoto}\\Theorem 1.1};
\node[innerstep] (I) at (0,-2.4) {Integral by residue\\Proposition \ref{prop:pair}};
\node[result] (A) at (1,-2.4) {Theorem \ref{thm:A}};
\node[result] (E) at (2,-2.4) {Corollary \ref{thm:C}};
\node[innerstep] (S) at (0,-3.6) {Restriction to $p\Zp$\\Lemma \ref{lem:restrict}};
\node[result] (B) at (1,-3.6) {Theorem \ref{thm:B}};
\foreach \i/\j in {M/P,M/R,C/R,D/R,P/I,I/A,R/A,N/A,N/E,D/N,S/B,A/E,B/E}
 \draw[arr] (\i)--(\j);
\draw[arr] (P.west) -- ++(-.09,0) |- (S.west);
\draw[arr] (I) -- (B);
\draw[arr,preaction={draw=white,line width=2.3pt,-}] (R.south east) -- ++(.09,-.2) |- (B.east);
\end{tikzpicture}
\end{center}
Dashed boxes denote external inputs and shaded boxes the main claims.
The digit test checks the units needed when applying \cite{Nemoto}.
The arrow from Theorem~\ref{thm:A} to Corollary~\ref{thm:C} denotes
reuse of its truncation argument for periodic digits. The gamma
identities of \cite{Morita} enter both residue calculations. The
continuity in Lemma~\ref{lem:f} is also used when passing from
terminating polynomials to arbitrary parameters.

\section{A bounded integral and reflected truncations}\label{sec:reflect}
For $m\ge0$ put $U_x(m)=\prod_{0\le j<m,\,x+j\in\unit}(x+j)$.
To handle the potential division by $p$ in \eqref{eq:D}, define for
independent $a,b,c\in\Zp$
\[
 f_{a,b;c}(k)=
 \begin{cases}
 d_0,&k=0,\\
 1/k,&p\nmid k,\\
 (1-U_c(k)U_1(k)/(U_a(k)U_b(k)))/k,& k>0,\ p\mid k.
 \end{cases}
\]
The use of unit products permits zero upper Pochhammer factors.

\begin{lemma}\label{lem:f}
The function $f=f_{a,b;c}$ extends jointly continuously to
$(a,b,c,k)\in\Zp^4$ with values in $\Zp$. For $c\notin\negint$,
\[
 C_k f(k)=D_k(1)\qquad(k\ge0).
\]
\end{lemma}
\begin{proof}
For $x,y$ positive integers congruent modulo $p^s$, $s\ge1$, the
difference of their shifted digammas is a sum over complete blocks of
$p^s$ terms. In each block the unit reciprocals sum to zero modulo $p^s$
by pairing opposite residues. This proves continuity of the harmonic
extension and gives $\wt(0)=\wt(1)=0$. The shift law is
$\wt(x+1)-\wt(x)=1/x$ on units and zero on $p\Zp$, by density.

If $k>0$ and $\vv(k)=s\ge1$, then for any positive integer $x$,
\[
 \frac{U_x(k)}{U_1(k)}
 =\prod_{\substack{1\le h<x\\p\nmid h}}\left(1+\frac{k}{h}\right)
 \equiv 1+k\wt(x)\pmod{p^{2s}}.
\]
The equality follows by computing $U_1(x+k-1)$ in two ways. The
congruence extends to $x\in\Zp$ by continuity at fixed $k$. Multiplying
the expansions and inverting the unit denominator gives
$f(k)\equiv d_0\bmod p^s$. This is uniform at zero and gives the
unit-product estimate of \cite[Lemma~4.5]{Nemoto} in our setting.

If $k,k'>0$ agree modulo $p^h$ with $h>s=\vv(k)\ge1$, each additional
block of length $p^h$ gives the same unit product modulo $p^h$ for any
starting parameter. The ratio in $f$ is therefore unchanged modulo
$p^h$. Its difference from one is divisible by $p^s$.
Changing the numerator and then the denominator in $f$ costs at most
$s$ digits, since $\vv(1/k-1/k')\ge h-2s$. This proves uniform
continuity in $k$ on each fixed valuation class. At fixed integral $k$
the parameter dependence is continuous, so uniform approximation by
these functions gives joint continuity. The unit case uses just $1/k$.

Finally,
\[
 (x)_{pm}=p^m(x')_mU_x(pm)
\]
because the indices of the nonunit factors are $[x]+pj$ for $0\le j<m$.
This gives $C_{pm}U_c(pm)U_1(pm)=C'_m U_a(pm)U_b(pm)$ even when an
upper factor vanishes. It proves the formula for multiples of $p$.
The other cases follow directly from \eqref{eq:D}.
\end{proof}

For $a,b\in\Zp$ let $\Mu$ be the bounded measure on $\Zp$ with
binomial moments
\begin{equation}\label{eq:mom}
 \Mu\left(\binom{x}{j}\right)
 =(-1)^j\frac{(a)_j(b)_j}{(j!)^2}
 =(-1)^j\binom{-a}{j}\binom{-b}{j}.
\end{equation}
Indeed $\binom{x}{j}$ is integral on $\Zp$ by density of the
nonnegative integers. Mahler's theorem \cite{Mahler} writes every
continuous $g:\Zp\to\Qp$ uniquely as $\sum_j g_j\binom{x}{j}$ with
$g_j\to0$ and $\sup_j|g_j|_p=\|g\|_\infty$. Pairing this expansion
with \eqref{eq:mom} defines a functional of norm one since the zeroth
moment is one. Each finite sum is continuous in $a,b$ and the tails
are bounded uniformly by $\sup_{j>J}|g_j|_p$. Thus $\Mu(g)$ is continuous
in the parameters. A jointly continuous integrand may vary with the
parameters as well, by uniform continuity on the compact product.

\begin{lemma}\label{lem:reflect}
Suppose $c=a+b\notin\negint$, all $C_k\in\Zp$ and $S_e\in\unit$ for
$e\ge1$. For every continuous $g:\Zp\to\Qp$,
\[
 \lim_{e\to\infty} S_e^{-1}\sum_{0\le k<p^e}C_k g(k)=\Mu(g).
\]
In particular $L(1)=\Mu(f)$.
\end{lemma}
\begin{proof}
Put $q=p^e$ and write $Y=F_q$. The coefficient recursion
$(j+1)(j+c)C_{j+1}=(j+a)(j+b)C_j$ gives
\[
 t(1-t)Y''+[c-(a+b+1)t]Y'-abY
 =-q(q+c-1)C_qt^{q-1}.
\]
In this equation primes on $Y$ denote derivatives. On substituting
$t=1-z$, the derivative coefficient becomes $1-(a+b+1)z$ since
$a+b=c$. Write $Y(1-z)/S_e=\sum_j u_{q,j}z^j$. Then $u_{q,0}=1$ and
\[
 (j+1)^2u_{q,j+1}-(j+a)(j+b)u_{q,j}
 =[z^j]\frac{-q(q+c-1)C_q(1-z)^{q-1}}{S_e}\in p^e\Zp .
\]
The sequence $w_j=(a)_j(b)_j/(j!)^2$ solves the homogeneous recursion
with $w_0=1$. Subtracting, and paying $2\vv(j+1)$ at step $j+1$,
gives inductively $\vv(u_{q,j}-w_j)\ge e-2\vv(j!)$.
For fixed $j$ the right side tends to infinity. The finite averages of
$\binom{x}{j}$ equal $(-1)^ju_{q,j}$, and the finite functionals
have norm at most one. Uniform approximation using the Mahler expansion
proves the limit for $g$. Take $g=f$ and apply Lemma~\ref{lem:f}.
\end{proof}

\section{Terminating polynomials and the first digit}
Fix $m\ge0$ and $c\in\Zp\setminus\negint$. Use the parameters $a=-m$,
$b=c+m$. Set
\[
 P_m(t;c)=\sum_{k=0}^m C_k t^k,\qquad
 V_m(c)=P_m(1;c),\qquad I_m(c)=\sum_{k=1}^m C_k/k.
\]
The following identity computes both the total mass and the logarithmic
term. We include the residue calculation to fix the signs.

\begin{lemma}\label{lem:jacobi}
One has
\[
 V_m(c)=\frac{(-1)^m m!}{(c)_m},\qquad
 I_m(c)=-\sum_{h=1}^m\frac1h-\sum_{h=0}^{m-1}\frac1{c+h},\qquad
 \mu_{-m,c+m}=\frac{1}{V_m(c)}\sum_{k=0}^m C_k\delta_k ,
\]
where $\delta_k$ denotes evaluation at $k$.
\end{lemma}
\begin{proof}
Consider the partial fraction identity
\begin{equation}\label{eq:pf}
 \sum_{k=0}^m\frac{C_k}{z+k}
 =\frac{m!}{(c)_m}\frac{(c-z)_m}{(z)_{m+1}}.
\end{equation}
At $z=-k$ the residue on the right is
\[
 \frac{m!}{(c)_m}\frac{(c+k)_m}{(-1)^k k!(m-k)!}
 =(-1)^k\binom{m}{k}\frac{(c+m)_k}{(c)_k}=C_k.
\]
Both sides tend to zero at infinity, so their difference is a polynomial
vanishing there. After multiplication by $z$, the limit at infinity
gives $V_m(c)$ and the derivative at zero gives $I_m(c)$, by logarithmic
differentiation of $\prod_{h=0}^{m-1}(1-z/(c+h))/
\prod_{h=1}^m(1+z/h)$.

Since $C_{m+1}=0$, the reflected recursion of Lemma~\ref{lem:reflect}
is homogeneous for the polynomial $P_m$ with cutoff $m+1$.
Its initial value after division by $V_m(c)$ is one. Thus
\[
 P_m(1-z;c)/V_m(c)=\hyp(-m,c+m;1;z).
\]
The binomial moments agree with \eqref{eq:mom}. The normalized masses
are integral because
\[
 \frac{C_k}{V_m(c)}
 =(-1)^{k+m}\binom mk\frac{(c+k)_m}{m!}
 =(-1)^k\binom mk\binom{-c-k}{m}.
\]
Equality on continuous functions follows from the binomial expansion.
\end{proof}

To express the contribution of a carry, we recall that the integer
products defining $\Gamma_p$ extend continuously to units in $\Zp$.
Indeed a block of $p^r$ successive factors contributes the product of all
units modulo $p^r$, which is $-1$ by inverse pairing since $p$ is odd.
The sign $(-1)^{p^r}$ cancels this factor. The extension satisfies
$\Gamma_p(0)=1$ and $\Gamma_p(x+m)/\Gamma_p(x)=(-1)^mU_x(m)$ for
$m\ge0$, by the product formula and continuity.

\begin{proposition}\label{prop:pair}
For all $a,b\in\Zp$ and $c=a+b$, including $c\in\negint$, the integral
is given by
\begin{equation}\label{eq:pair}
 \mu_{a,b}(f_{a,b;c})=
 \begin{cases}
 0,&[a]+[b]<p,\\
 -\Bp(a,b),&[a]+[b]\ge p .
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
First let $a=-m$, $m=ph+A$, $0\le A<p$, and let $c$ be a rational
$p$-adic integer which is not an integer. Put $C=[c]$ and
$\delta=\bbone_{A>C}$. Then $a'=-h$, $b'=c'+h+\delta$, and
$[a]+[b]=C+p\delta$. The terms with $k$ divisible by $p$ in
\eqref{eq:D} involve the polynomial with upper parameters $-h$ and
$c'+h+\delta$. When $\delta=1$, increasing $c'+h$ by one multiplies
the $k$th coefficient by $(c'+h+k)/(c'+h)$. Its logarithmic sum
therefore increases by $(V_h(c')-1)/(c'+h)$. All the denominators
here are nonzero. By Lemmas~\ref{lem:f} and \ref{lem:jacobi},
\begin{equation}\label{eq:inter}
 V_m(c)\mu_{-m,c+m}(f)
 =d_0+ I_m(c)-\frac1p I_h(c')
   -\delta\frac{V_h(c')-1}{p(c'+h)}.
\end{equation}

The shift law for $\wt$ gives
\[
 d_0=\sum_{\substack{1\le j\le m\\p\nmid j}}\frac1j
       +\sum_{\substack{0\le j<m\\c+j\in\unit}}\frac1{c+j}.
\]
For the first sum this uses $\wt(0)-\wt(-m)$ and the negative
denominators between $-m$ and $-1$. The nonunits omitted in the first
sum are $p,2p,\ldots,hp$. In the second sum they are
$c+C+pj=p(c'+j)$ for $0\le j<h+\delta$, since $C+ph<m$ exactly when
$A>C$. Subtracting the two full harmonic sums yields
\[
 d_0+ I_m(c)=\frac1p I_h(c')-\frac{\delta}{p(c'+h)}.
\]
Thus \eqref{eq:inter} is zero when $\delta=0$ and equals
$-V_h(c')/(p(c'+h))$ when $\delta=1$.
The same count of nonunits yields
\[
 \frac{V_h(c')}{V_m(c)}
 =(-1)^{m-h}\frac{U_c(m)}{U_1(m)}\bigl(p(c'+h)\bigr)^\delta .
\]
Finally $\Gamma_p(-m)=(-1)^h/U_1(m)$, since
$U_{-m}(m)=(-1)^{m-h}U_1(m)$. Together with
$\Gamma_p(c+m)/\Gamma_p(c)=(-1)^mU_c(m)$ this proves \eqref{eq:pair}
for the chosen parameters.

For arbitrary $a,c\in\Zp$, take $m$ to be the least residue of $-a$
modulo successively larger powers of $p$, and approximate $c$ independently
by nonintegral rationals in its first residue class. Then $-m\to a$
and the corresponding second parameter tends to $c-a$. The digit
condition stays fixed. Lemma~\ref{lem:f}, continuity of the moments
and continuity of $\Gamma_p$ give the claim. This step interpolates
an integral even when $C_k$ would be undefined.
\end{proof}

\section{Integral weights and identification at one}\label{sec:identify}
To recognize the integral as a limit of truncations we must check
both hypotheses of Lemma~\ref{lem:reflect}. The digit condition
gives the exact reduction of the denominator.

\begin{lemma}\label{lem:digits}
Under the digit hypotheses of Theorem~\ref{thm:B}, all $C_k\in\Zp$ and
\[
 S_e\equiv\prod_{i=0}^{e-1}\binom{A_i+B_i}{A_i}^{-1}\pmod p .
\]
\end{lemma}
\begin{proof}
Write $\rho_h(x)$ for the least residue of $x$ modulo $p^h$.
For $\binom{x}{k}\ne0$, counting the multiples of $p^h$ among
$x,x-1,\ldots,x-k+1$ and subtracting the contribution of $k!$ gives
\[
 \vv\binom{x}{k}=\sum_{h\ge1} E_h(x,k),\qquad
 E_h(x,k)=\bbone_{\rho_h(k)>\rho_h(x)}.
\]
Indeed the $\lfloor k/p^h\rfloor$ full blocks contribute equally,
and the remaining block contains the residue $\rho_h(x)$ precisely
under the indicated inequality. Since there are no carries,
$\rho_h(-c)=\rho_h(-a)+\rho_h(-b)$. If $E_h(-c,k)=1$ then both upper
indicators are one. In
\[
 C_k=(-1)^k\binom{-a}{k}\binom{-b}{k}\bigg/\binom{-c}{k}
\]
the contribution at level $h$ is therefore nonnegative, and it vanishes
exactly when both upper indicators vanish. This proves integrality.
The unit condition is $k_i\le\min(A_i,B_i)$ at each digit $k_i$ of $k$.
Indeed a violation at place $i$ forces an excess modulo $p^{i+1}$,
and digitwise inequalities give all the residue inequalities. A zero
upper binomial also violates the digit condition and gives $C_k=0$.

For unit terms, the three binomials reduce digitwise modulo $p$ by
Lucas' congruence, obtained for nonnegative integers by expanding
$(1+X)^x$ modulo $p$ as a product of $(1+X^{p^i})^{x_i}$ and then
by continuity for $x\in\Zp$. As $p$ is odd, $(-1)^k=\prod_i(-1)^{k_i}$.
Thus $S_e$ factors into sums over single digits. For each $A=A_i$,
$B=B_i$, $D=A+B<p$, the required sum is
\[
 \sum_{r=0}^{\min(A,B)}
 (-1)^r\binom Ar\binom Br\bigg/\binom Dr=\binom DA^{-1}.
\]
To see this, fix $B$ distinguished elements in a set of $D$ elements
and choose a uniformly random subset of size $A$. The probability
that it avoids all distinguished elements is $1/\binom DA$.
Inclusion--exclusion gives the displayed sum, since the probability
of containing $r$ specified elements is $\binom Ar/\binom Dr$.
This rational identity reduces modulo $p$, proving the lemma.
\end{proof}

\subsection{Specialization to rational parameters}
Suppose that $a,b,c$ are rational $p$-adic integers outside $\negint$
and satisfy the hypotheses of Lemma~\ref{lem:digits}. Nemoto's
Theorem~1.1 uses Dwork's conditions as stated in \cite[Theorem~2.1]{Nemoto}.
To meet those conditions assume also that,
if $c\ne1$, each successive Dwork prime of $c$, including $c$ itself,
is a unit and $\max(A_i,B_i)<A_i+B_i$ at every place. For $c=1$ the
list of nontrivial lower parameters is empty. The digit test applies
after every dash, because removal of the first digit preserves the
addition law. Thus every dashed truncation of length $p$ is a unit at
one, as required by \cite[Corollary~3.5]{Nemoto}. For each lift the
special value is the limit of the finite ratios $L_e(\lambda)$.
More explicitly, the power series congruences for levels $u\ge e$
in \cite[Theorem~1.1]{Nemoto} imply after cross-multiplication
\[
 \left(\sum_{k<p^u}D_k(\lambda)t^k\right)F_{p^e}(t)
 \equiv
 \left(\sum_{k<p^e}D_k(\lambda)t^k\right)F_{p^u}(t)\pmod {p^e}.
\]
Here both sides are polynomials. Evaluation at one and division by
$S_eS_u$ gives $L_u(\lambda)\equiv L_e(\lambda)\pmod{p^e}$.
This use of truncations avoids evaluating the individual infinite
series at their boundary.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
For $a=i/N$, $b=j/N$ and $N\mid p-1$, the digits of $-a,-b$ are
constant and equal to $(p-1)i/N,(p-1)j/N$, respectively, by summing
a geometric series. They are positive and their sum is at most $p-1$.
The three parameters are fixed by the dash, with $c$ a unit. Hence
all the preceding hypotheses hold. By Lemmas~\ref{lem:digits}
and \ref{lem:reflect} and Proposition~\ref{prop:pair},
$\Fcal^{(\sigma_1)}_{a,b;c}(1)=L(1)=0$.
The finite ratio is zero modulo $p^e$ by the cross-product congruence.
Multiply by $S_e$ and use $C'_k=C_k$ in \eqref{eq:D} to obtain the
asserted finite statement.
\end{proof}

\section{Changing the Frobenius lift}\label{sec:lifts}
Only the terms indexed by $p\Zp$ change with $\lambda$. For $x\in p\Zp$
put $R(x)=1-x f_{a,b;c}(x)$, a continuous unit. At $x=pm$ for $m\ge0$
it equals $U_c(pm)U_1(pm)/(U_a(pm)U_b(pm))$.
\begin{lemma}\label{lem:restrict}
Let $a,b\in\Zp$, $c=a+b$ and $[a]+[b]<p$. For continuous
$g:\Zp\to\Qp$ one has
\[
 \Mu\bigl(\bbone_{p\Zp}(x)R(x)g(x/p)\bigr)
 =\Bp(a,b)\mu_{a',b'}(g).
\]
The integrand on the left is extended by zero off $p\Zp$.
\end{lemma}
\begin{proof}
First specialize as in Proposition~\ref{prop:pair} to $a=-m$,
$b=c+m$ with $\delta=0$. Then $a'=-h$ and $b'=c'+h$.
By Lemma~\ref{lem:jacobi} and $C_{pk}R(pk)=C'_k$, the left side is
\[
 \frac{1}{V_m(c)}\sum_{k=0}^h C'_k g(k)
 =\frac{V_h(c')}{V_m(c)}\mu_{-h,c'+h}(g).
\]
The ratio computed in Proposition~\ref{prop:pair} is $\Bp(a,b)$
because $\delta=0$. The same approximating pairs are dense in this
digit range. Both sides are continuous there by Lemma~\ref{lem:f},
the moment formula and continuity of the dash on a fixed residue class.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Lemma~\ref{lem:digits} establishes the unit assertion.
For $\lambda\in1+p\Zp$ define
\[
 h_\lambda(y)=\begin{cases}
 (\lambda^y-1)/y,&y\ne0,\\
 \log\lambda,&y=0 .
 \end{cases}
\]
For $y\in\Zp$ the uniformly convergent expression
\[
 h_\lambda(y)=\sum_{j\ge1}\binom{y-1}{j-1}\frac{(\lambda-1)^j}{j}
\]
proves continuity and integrality. Indeed the terms have valuation at
least $j-\vv(j)$, which tends to infinity, and at zero the series is
the logarithm. For $k\ge0$, \eqref{eq:D} gives
\[
 D_k(\lambda)-D_k(1)=-\frac{C_k}{p}
 \bbone_{p\Zp}(k) R(k) h_\lambda(k/p).
\]
The term $k=0$ is included since $R(0)=1$.
Lemmas~\ref{lem:reflect} and \ref{lem:restrict} and the zero in
\eqref{eq:pair} now yield
$L(\lambda)=-p^{-1}\Bp(a,b)\mu_{a',b'}(h_\lambda)$.

For $u\in1+p\Zp$, the binomial expansion of $u^y$ and \eqref{eq:mom}
give
\[
 \mu_{a',b'}(u^y)
 =\sum_{j\ge0}\frac{(a')_j(b')_j}{(j!)^2}(1-u)^j
 =\hyp(a',b';1;1-u).
\]
The series for $h_\lambda$ is the termwise integral of $u^{y-1}$ from
one to $\lambda$. Its uniform bound in $y$ allows the bounded measure
to act term by term. This proves \eqref{eq:B}.

Write $\hyp(a',b';1;1-u)/u=\sum_{j\ge1} b_j(u-1)^{j-1}$.
Then $b_1=1$ and $b_j\in\Zp$ by the two integral series. Thus
\[
 L(1+pz)=-\Bp(a,b)
 \left(z+\sum_{j\ge2}b_j\frac{p^{j-1}}{j}z^j\right).
\]
For odd $p$ and $j\ge2$ we have $j-1-\vv(j)\ge1$,
since $3^{j-1}>j$. The sum beyond the linear term is therefore
$p$ times a convergent power series with integral coefficients tending
to zero. The difference of its values at $z,w$ is divisible by
$p(z-w)$, by factoring $z^j-w^j$. As $\Bp(a,b)$ is a unit,
the displayed map preserves the distance between every pair.
It induces injections, hence bijections, on every finite ring
$\Zp/p^e\Zp$. Unique preimages are compatible under reduction, giving
surjectivity by completeness. Taking $w=0$ proves the valuation law.
\end{proof}

\section{Finite precision and examples}\label{sec:periodic}
The infinite sums in Theorem~\ref{thm:B} have just been controlled
using fixed moments. Their convergence by itself gives no prescribed
rate. Strictly positive upper digits let us recover Nemoto's full
precision at each finite level.

\begin{proof}[Proof of Corollary~\ref{thm:C}]
First suppose the two digit strings are periodic from the start, of
common period $s$. If $U=\sum_{i<s}A_i p^i$ and $V=\sum_{i<s}B_i p^i$,
then $a=U/(p^s-1)$ and $b=V/(p^s-1)$. Here $U,V>0$ and
$U+V\le p^s-1$. Every dash rotates the digits. Thus every dashed lower
parameter is a unit and both upper digits are strictly less than the
lower digit at every step. Section~\ref{sec:identify} gives
$L_e(\lambda)\equiv L(\lambda)\pmod{p^e}$ for every allowed lift.
In the general case repeat the first $s$ digits of each upper string.
The resulting periodic strings still satisfy the digit conditions and
converge to the given pair. For fixed $e$ and $\lambda$, the finite
ratio depends continuously on this pair, since $S_e$ is a unit and the
finitely many lower Pochhammer symbols at $c,c'$ are nonzero there.
The expression for $L(\lambda)$ in \eqref{eq:B} is also continuous,
by the uniform bounds on the integrated series and continuity of
the dash and gamma factors. Thus the difference still lies in the
closed set $p^e\Zp$. Set $\lambda=1$, use $L(1)=0$ from
Theorem~\ref{thm:B} and multiply by $S_e$ to get the last assertion.
\end{proof}

\subsection{A strict lower parameter}
For $p=5$, $N=4$, $i=j=1$, the digits of $-a,-b$ are all one.
The digits of $-c$ are all two. Modulo five, $\wt(1/4)\equiv
1+1/2+1/3\equiv1$ and $\wt(1/2)\equiv1+1/2\equiv4$.
Hence $d_0\equiv3$. Only the positive index $k=1$ gives a unit
in the first block and $C_1=1/8\equiv2$. Thus $S_1\equiv3$ and the
logarithmic numerator is zero modulo five. At $\lambda=6$ the numerator
changes by $-\log(6)/5\equiv-1$, giving $L(6)\equiv3\pmod5$.
Equivalently, $\Bp(1/4,1/4)\equiv\Gamma_5(4)^2/\Gamma_5(3)\equiv2$
and the first term of \eqref{eq:B} gives the same residue.

\subsection{A carry and a zero digit}
At $a=b=-1$, $p$ odd, one has $[a]+[b]=2$ and the integral vanishes.
By contrast $a=1$, $b=-1$ gives $[a]+[b]=p$. Here $c=0$, so the ordinary
series has a zero lower factor. The moments \eqref{eq:mom} are $1,1,0,\ldots$,
hence the measure is evaluation at one and its integral against $f$ equals
one. This agrees with $-\Gamma_p(1)\Gamma_p(-1)/\Gamma_p(0)=1$.
Thus even when the integral exists on a carry class it cannot in general
be interpreted as a hypergeometric value.

Zero digits can also occur without a carry. For $a=-1$, $b=2$, $c=1$
the upper digit strings are $(1,0,0,\ldots)$ and $(p-2,p-1,p-1,\ldots)$.
Here $F_{p^e}(t)=1-2t$ for every $e\ge1$ and $a'=0$. Since
$\wt(-1)=\wt(2)=1$, the numerator at one is $2-2-\log(\lambda)/p$.
The quotient is $\log(\lambda)/p$, as in \eqref{eq:B} with
$\Bp(-1,2)=-1$. For arbitrary strings containing zeros the finite
precision statement of Corollary~\ref{thm:C} requires a separate
argument. Our limit formula does not require that precision.

\subsection{A three-cycle and an aperiodic example}
Take $(a,b)=(1/7,2/7)$ and $p>7$ with $p\equiv2,4\pmod7$.
For $x=d/7$ with $1\le d<7$, its dash has numerator the least
positive residue of $p^{-1}d$ modulo seven, since $7x'= (d+7[x])/p$.
Thus the pairs of numerators run through $(1,2),(2,4),(4,1)$ in
one of the two cyclic orders. Their sums are less than seven, so the
lower parameter at every step is the sum of the dashed pair.
Each upper digit $px'-x$ is strictly positive since $p>7$.
The digits therefore add without carries and Corollary~\ref{thm:C}
applies, although the initial pair is not fixed by the dash.

For a nonperiodic instance set $p=5$, $A_i=1$ and $B_i=1$ except
at $i=1,2,4,8,\ldots$, where $B_i=2$. These specify $-a$ and $-b$.
The digits of $-c$ are two or three, so $c\notin\negint$. The
unbounded gaps between successive twos in the string for $-b$ rule
out eventual periodicity. The same finite precision still holds.

\section{Code and reproducibility}
The companion files are archived at Zenodo, \href{https://doi.org/10.5281/zenodo.25765547}{doi:10.5281/zenodo.25765547}, directory \texttt{N5/}.

The proofs use exact identities and convergent series. As a separate
check, run \texttt{python3 check.py} with the standard library of
Python 3.9 or later. For $p=3,5,7,11$, the program compares the
terminating identities in 434 cases, 178 of them with a carry.
It also compares 870 finite ratios against \eqref{eq:B} modulo
$p^e$ and checks all residue classes for 174 induced permutations.
The latter tests include periods one, two and three. Terms with degree
$j>2e$ in the integrated series can be dropped because
$j-1-\vv(j)\ge e$. These checks are independent of the proofs.

\section*{Provenance statement}
OpenAI's ChatGPT and Codex assisted with derivations, literature searches, writing and checks. The text mixes human-written and AI-generated material. The authors report partial human understanding; independent human verification of the complete argument remains pending.

\end{document}